\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=28mm,top=26mm,bottom=28mm]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor,graphicx}
\definecolor{refink}{RGB}{13,70,106}
\usepackage[colorlinks=true,linkcolor=refink,citecolor=refink,urlcolor=refink,pdfauthor={Mingon Kim}]{hyperref}
\usepackage{xurl}
\newtheorem{thm}{Theorem}
\newtheorem{lem}[thm]{Lemma}

\theoremstyle{definition}

\newtheorem{cert}[thm]{Certificate}
\newcommand{\R}{\mathbb R}

\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathcal P}

\newcommand{\code}[1]{\texttt{\detokenize{#1}}}
\newcommand{\emailaddress}{}
\author{Mingon Kim\\[-1pt]\small Independent researcher, Busan, Republic of Korea\emailaddress}
\date{}
\allowdisplaybreaks[2]
\title{\bfseries Sharp exponents for coefficientwise powers of real-rooted polynomials through degree twelve}
\begin{document}
\maketitle
\begin{abstract}
Let $T_p$ raise each coefficient of a polynomial to the positive real power $p$. For positive-coefficient real-rooted inputs of degree at most $n$, we determine the entire set of powers preserving real-rootedness for $7\le n\le12$ and give a separate verification in degree six. In each case it is $\{1\}\cup[\gamma_n,\infty)$, where $\gamma_n$ is determined by a double zero for $(1+X)^n$. At the threshold, only scaled binomial inputs give a multiple zero. A second variation bounds the number of distinct input roots in terms of the index of a collision. We combine this bound with a test using directional derivatives of binary forms and a finite interval calculation. The ancillary files contain the programs for the computer-assisted parts of the proof.
\end{abstract}

\section{The thresholds}
Write $\HH_m$ for the degree-$m$ polynomials with every coefficient strictly positive and every zero real. Set
\[
 T_p\Big(\sum_{k=0}^m a_k X^k\Big)=\sum_{k=0}^m a_k^p X^k,\quad
 \PP_n=\{p>0:T_p\HH_m\subseteq\HH_m\ \text{for }0\le m\le n\}.
\]
Let $\alpha_n$ be the infimum of the $b>0$ such that $[b,\infty)\subseteq\PP_n$. Wang and Zhang \cite{W} established existence of a finite bound for each degree, as discussed in \cite[p.~259]{K} and \cite[\S1.2]{KM}. Khare asks for the critical exponents in Question 38.4 of \cite{K}. The specific input $(1+X)^n$ leads to
\[
 F_n(p,t)=\sum_{k=0}^n\binom nk^p(-t)^k .
\]
Kabluchko and Marynych \cite[Theorem 1.1]{KM} classify the powers valid for this family simultaneously in every degree. Here the exponent depends on $n$, and the inputs range over all of $\HH_m$.

\begin{thm}\label{main}
For each row of Table~\ref{contacts}, the open rectangle
$(L_n,L_n+10^{-30})\times(A_n,A_n+10^{-20})$ contains a unique solution $(\gamma_n,\tau_n)$ of $F_n=\partial_t F_n=0$. Then
\[
 \PP_n=\{1\}\cup[\gamma_n,\infty),\qquad \alpha_n=\gamma_n .
\]
Above $\gamma_n$ every output has simple negative zeros. At $\gamma_n$ a multiple zero occurs precisely for the inputs $a(1+rX)^n$, $a,r>0$. The two double zeros are $-\tau_n/r^{\gamma_n}$ and $-1/(\tau_n r^{\gamma_n})$, with all remaining zeros simple.
\end{thm}

\begin{table}[ht]
\centering\small
\caption{Rational lower endpoints. The double zero of smaller modulus occupies positions $j,j+1$ in order of increasing modulus.}\label{contacts}
\begin{tabular}{@{}crrc@{}}\toprule
$n$&$L_n$&$A_n$&$j$\\\midrule
6&1.201261761975059112826271357796&0.74054997220767268341&2\\
7&1.222700389680435300402135175734&0.64331596982533810209&2\\
8&1.243053043968811796046531530601&0.55551731784381972417&2\\
9&1.258457142998567792216705407127&0.48655710029920634414&2\\
10&1.279504389717367886910340147394&0.80791679308487808731&4\\
11&1.300055878721378069987597517669&0.72650160594724735240&4\\
12&1.320289339820331251607138107542&0.65061523307511800539&4\\\bottomrule
\end{tabular}
\end{table}

The quartic preprint \cite{A}, the author's quintic result \cite{Q} and Senge's quintic paper \cite{Sq} give context for the lower degrees. The root separation and tangent arguments below follow the approach in \cite{A,Q}. Senge's public notes \cite[Theorem 4]{Six} already give the sharp sextic exponent. We include an independent certificate for that case for the induction. Senge \cite[Theorems 1 and 4]{S} proves the existence of a common eventual bound and gives sufficient bounds of $2$ through degree eight and $2.2441,2.5076,2.7362$ in degrees nine to eleven. Our focus is the sharp classification in degrees seven to twelve. No inference from these rows to arbitrary degree is needed.

The proof proceeds from the last possible failure. At this power real-rootedness holds for \emph{every} input, and one output must have a multiple zero. Two tests below exploit this global hypothesis. One uses the inertia of a diagonal quadratic form, the other kills a binary form by directional differentiation. The remaining problem is to exclude a specified gap closing between ordered roots. This distinction is useful because requiring a single list of separating points for every output in a box is expensive.

\section{The lower bounds and the isolated contacts}
\begin{cert}\label{lower}
The isolations in Table~\ref{contacts} hold. Let $(b_6,\ldots,b_{12})$ be
\[ (1.1477,1.201,1.222,1.243,1.258,1.279,1.300). \]
The binomial input fails for every $b_n\le p<\gamma_n$.
\end{cert}
\begin{proof}
Here are precise finite tests, implemented independently of the outer computations in \code{anc/arb_finite.py}. All decimals defining endpoints are rational. Write $F=F_n$ and $H_i=t^i\partial_t^iF/i!$. On the closed rectangle check $H_2<0$, $F_p>0$ and opposite signs $+,-$ of $H_1$ on the left and right $t$ edges. The unique maximum in $t$ increases strictly with $p$. At the lower $p$ edge verify
\[
 F(L_n,A_n)+10^{-20}\sup|H_1|/A_n<0 ,
 \qquad F(L_n+10^{-30},A_n)>0 .
\]
This proves the isolation. At contact the reciprocal point is a second double zero. To count the simple zeros, scan $t=k/1000$, $1\le k\le1000$, in order, omitting 1 in odd degree. Starting from $t=0$, retain the next point with certified opposite sign throughout the $p$ interval. There are $\lfloor n/2\rfloor-2$ changes, with $j-1$ retained positive points before the contact. Each retained interval contributes at least one crossing counted with odd multiplicity, and the double zero contributes two additional zeros even if interior to such an interval. Reflection, and the zero at 1 for odd $n$, exhaust the degree. For the rank, the last point before contact has negative sign and the local maximum is zero. The signs immediately on either side are negative. The degree count thus assigns any additional crossing in this gap to the right of the contact.

Fix $t=\tau_n$, $\delta=\gamma_n-p$, and let $M_i$ be the average of $\partial_pH_i$ over $[p,\gamma_n]$. Thus
\[
 (2H_0H_2-H_1^2)/\delta=-2M_0 H_2-\delta M_1^2 .
\]
For $n\ge7$ bound the right side below on $[b_n,L_n+10^{-30}]$ by $-2\inf(\partial_p H_0)\sup H_2-(L_n+10^{-30}-b_n)\sup|\partial_p H_1|^2$, checking both signs and strict positivity. In degree six first replace $b_6$ in this test by $(b_6+L_6)/2$ and bound $2H_0H_2-H_1^2$ directly on the omitted interval. The program uses 256-bit balls, third-order Taylor expansion in $p$ at the midpoint and the interval fourth derivative for the remainder. A real-rooted polynomial has $(F_t)^2-FF_{tt}\ge0$ by logarithmic differentiation, so these signs prove failure.
\end{proof}

The intervals overlap consecutively. For $0<p<1$ use the discriminant for $(1+X)^2$. For $1<p\le1.1477$ the value $6^p-2\cdot4^p+2$ at $-1$ for the quartic is negative by strict convexity after division by $4^p$ and the endpoint test in the code. With only negative zeros, a reciprocal monic quartic has nonnegative value there by pairing reciprocal zeros. Finally $T_1$ is the identity.

\section{Where an obstruction must occur}
For $m\le10$ the Newton ratios $a_i^2/(a_{i-1}a_{i+1})$ are at least
$(i+1)(m-i+1)/(i(m-i))\ge36/25$. For $m\le7$ the lower bound improves to $5/3$. Thus the powered ratios exceed 4 for $p\ge4$ or, in the latter case, $p\ge11/4$. Indeed if $v_i=a_i^p$, then at $s_i=\sqrt{v_{i-1}/v_{i+1}}$ both adjacent terms of $\sum v_k(-s_i)^k$ have magnitude less than half that of the central term. The two alternating tails decrease outwards. Hence the signs at the increasing $s_i$, together with zero and infinity, give $m$ simple negative roots. For $m\le13$ we will use also the stronger upper bound $7/4$ in Appendix~\ref{angle}.

\begin{lem}\label{last}
Suppose all lower degrees have simple negative output roots for every $p\ge b$ and all sufficiently large powers work in degree $n$. If there is failure of real-rootedness for $p>b$ in degree $n$, the supremum $p_*$ of such failures has both properties below.
\begin{enumerate}
\item Every power $p\ge p_*$ preserves real-rootedness through degree $n$.
\item Some input of degree $n$ has a multiple output zero at $p_*$.
\end{enumerate}
\end{lem}
\begin{proof}
The first assertion follows by closedness for each input. Take a failing sequence with powers tending to $p_*$ and monic inputs $\prod_{i=1}^n(X+r_i)$ with $0<r_1\le\cdots\le r_n$. Pass to limits of the adjacent ratios in $[1,\infty]$. Split at each infinite ratio. For a block of length $s$ following $k$ factors put $u=r_{k+1}$ and $C=\prod_{i>k+s}r_i$. Along the sequence,
\[
 \frac{f(uX)}{u^{k+s}C}\longrightarrow X^k g(X),\qquad
 \frac{(T_p f)(u^p X)}{(u^{k+s}C)^p}\longrightarrow X^k T_{p_*}g(X)
\]
with $g\in\HH_s$ given by the limiting ratios in that block. With several blocks all these nonzero roots are simple. Their small sign-changing intervals are disjoint in the original variable for large indices, contradicting failure. With one block the same argument would work if the limit had only simple zeros.
\end{proof}

\subsection{A first and a second variation}
Assume that $p>1$ preserves degree $n$. Rescale a given multiple output zero to $-1$ and set
\[
 f=\prod_{i=1}^d(X+r_i)^{m_i}=\sum a_kX^k,\quad
 G=\prod_i(X+r_i)^{m_i-1},\quad h=n-d,\quad b_k=a_k^{p-1},
\]
with distinct $r_i>0$. Define $L(v)=\sum(-1)^kb_k v_k$ and
$B(v)=\sum(-1)^ka_k^{p-2}v_k^2$ on coefficient vectors.
\begin{lem}\label{inertia}
For $0\le s\le d$ one has
\begin{equation}\label{rec}
 \sum_{i=0}^{h}(-1)^i G_i b_{i+s}=0,\qquad G_i=[X^i]G.
\end{equation}
For a double zero in positions $j,j+1$ ordered by modulus,
$d\le \lfloor n/2\rfloor+1$ for $j$ even and $d\le\lceil n/2\rceil$ for $j$ odd. For multiplicity at least three, $d\le\lfloor(n-1)/2\rfloor$.
\end{lem}
\begin{proof}
For a two-sided analytic input curve $f_t=f+tv+t^2 w+O(t^3)$, write the cluster of $m$ output roots as $-1+y_i(t)$. The sums of the $y_i$ and their squares are analytic by the argument principle on a small fixed circle. The latter sum is nonnegative on both sides of zero and vanishes there. Thus $y_i=O(|t|)$ individually. The output value at $-1$ is
\[
 pt L(v)+pt^2\{L(w)+(p-1)B(v)/2\}+O(t^3)=O(t^m).
\]
Moving the groups and scaling realizes every $v$ in
$G\R[X]_{\le d}=\operatorname{span}\{f,f/(X+r_i):1\le i\le d\}$, as seen by division by $G$ and evaluation at $-r_i$. Hence $L$ vanishes there, proving \eqref{rec}.

For $m=2$ let $A=(T_pf)''(-1)$. Impose the one linear condition that the output derivative at $-1$ have zero first variation. Factoring off the two roots gives $y_1+y_2=O(t^2)$ and $y_1y_2\le(y_1+y_2)^2/4=O(t^4)$ as an upper bound. The outside factor tends to $A/2$. Thus $A(L(w)+(p-1)B(v)/2)\le0$. Separating two equal input roots in opposite directions gives $v=0$ and $w=-f/(X+r_i)^2$, whence $A L(f/(X+r_i)^2)\ge0$. For the group motions all cross terms are annihilated by $L$ and the within-group terms have nonnegative weights. Thus $A B(v)\le0$ on a subspace of dimension at least $d$. Count the even and odd coordinates of the diagonal form, observing that $A<0$ for $j$ even. For $m\ge3$ the second variation vanishes identically. Splitting equal roots first shows that $L(w)=0$ for the group motions. Then $B$ vanishes on the whole $(d+1)$-dimensional tangent space. Projection to either sign block must be injective. This gives the last assertion.
\end{proof}

\subsection{Two uses of the recurrence}
For $n\ge4$ and $p>6/5$ we also have $d\le n-3$. We recall the short argument from \cite{Q}. Since $b$ is positive and strictly log-concave, $h=0,1$ are impossible. For $h=2$ write $G=(X+u)(X+v)$ and $c_i=b_i/(uv)^{i/2}$. Then $c_{i-1}+c_{i+1}=(u+v)c_i/\sqrt{uv}$. The sequence is convex and $D=c_i^2-c_{i-1}c_{i+1}$ is constant and positive. Reversing if necessary we have $\Delta=c_1-c_0\ge0$ by log-concavity. Thus $D\le\Delta^2$ and $c_{n-1}\ge(n-1)\Delta$. At this end the Newton ratio of $b$ is at most $(n-1)^2/(n(n-2))\le9/8$. Both ends have ratio at least $(2n/(n-1))^{p-1}>9/8$, a contradiction.

\begin{lem}\label{binary}
Under the multiple-root hypothesis of Lemma~\ref{inertia}, no real linear combination
\[
 B_c(X,Y)=\sum_{k=0}^m\binom mk X^kY^{m-k}\sum_{i=0}^{n-m}c_i b_{i+k},
 \qquad h+1\le m\le n,
\]
can have $m$ distinct real projective zeros.
\end{lem}
\begin{proof}
Scaling the input argument by $\lambda>0$ is harmless by replacing $c_i$ with $c_i\lambda^{-i(p-1)}$. A binary form of degree at least two having distinct real projective zeros retains this property under any nonzero real directional derivative. Put the derivative along the $X$ axis. Rolle's theorem on $Y=1$ proves this directly, including a possible simple zero at infinity, which remains simple. Apply
$\partial_Y^{m-h-1}\prod_i(r_i\partial_Y-\partial_X)^{m_i-1}$
to $B_c$. The resulting linear form has both coefficients zero by \eqref{rec} with shifts $i,i+1$, since $n-m+1\le d$. This contradicts the preceding observation.
\end{proof}

\section{Two ways to certify a separating point}\label{test}
Use now $f=\prod_{i=1}^n(1+r_iX)$, so the $r_i$ in this representation are inverse root moduli. Given $z>0$, let
\[
 Q(X)=f(zX)/f(z)=\sum q_kX^k,\qquad
 q_k=[X^k]\prod_i(1-u_i+u_iX),\quad u_i=\frac{zr_i}{1+zr_i}.
\]
A sign $(-1)^j$ at $-z^p$ for the output is equivalent to
$\|q_I\|_p>\|q_{I^c}\|_p$, with $I=\{k:k\equiv j\bmod 2\}$. Choose fixed positive weights $w_k$ on $I$ of sum at most one and set
\[
 s=1-1/p,\quad U(s)=\sum_{k\in I} w_k^s q_k,\quad
 W(s)=\|q_{I^c}\|_{1/(1-s)}.
\]
H\"older gives $U(s)\le\|q_I\|_p$. Since $U-W$ is concave in $q$, strict positivity on a finite list suffices for its convex hull. The test is homogeneous so positive rescaling of list members is harmless. Both $U$ and $W$ are log-convex in $s$ by H\"older interpolation. On $[\ell,u]$ with midpoint $c$ check
\begin{equation}\label{holder}
 U(c)^2>\max\{U(u)W(\ell),U(\ell)W(u)\}.
\end{equation}
Indeed $U(s)U(\ell+u-s)\ge U(c)^2$ and the product $W(s)U(\ell+u-s)$ is bounded by its endpoint maximum. The zero-norm case follows directly.

For $1<p<2$ an optional shortcut for either endpoint comparison bounds $(a^2/b)^p$ from below and $x^p$ from above by
\[
 p v^{p-1}(2ta-t^2b)-(p-1)v^p,\qquad
 (2-p)y^{p-1}x+(p-1)y^{p-2}x^2 ,
\]
respectively, where $a=U(c)$, $b$ is the opposite endpoint value of $U$, $x$ is an adverse coordinate, $t\ge0$, $b,v,y>0$. These follow by completing a square, convexity of the power $p$ and concavity of the power $p-1$. Summing the latter expression over adverse coordinates gives the comparison after taking the $p$th powers. The shortcut is used only to certify \eqref{holder} at a list member.

\paragraph{Fixed and moving points.}
For a fixed $z$ take the lower and upper possible $u_i$ independently. Multiaffinity puts $q$ in the convex hull of the endpoint vectors. Repeated factors can be grouped by the numbers of endpoint choices.
A second option starts at the box midpoint with a proposed $z_0$ and fixes the corresponding $\sum u_i$. For each other input adjust $z$ to have that same sum. Strict monotonicity gives a continuous unique solution, bounded using the two opposite corners of the input box. Apply the resulting $z$ interval to each coordinate independently.

In the enlarged box of $u_i$ with fixed sum it suffices to take the vectors for which all coordinates away from their endpoints are equal. Indeed maximize an arbitrary linear functional on the coefficient vectors and break ties by maximizing $\sum u_i^2$. If two unequal interior values occur, their product varies in both directions at fixed sum. The functional is affine in that product and must be constant. Decreasing the product increases the tie-breaker. Separation now gives the convex hull assertion. The list is obtained by enumerating lower, upper and interior counts, fixing the common interior value by the sum.

\paragraph{Which gap?}
At a putative last failure, assume all powers from $p_*$ upwards preserve all inputs. If the strict sign holds throughout a box at one of the above test points, the count of root moduli below $z^p$ is constant along a path from the midpoint to any positive finite input at $p=p_*$. At the midpoint it suffices to show that count is $j$. One can verify all $n-1$ increasing sign tests there, keeping the specified test fixed, subdividing the exponent as needed. Alternatively move $p_*$ to the upper end $H$ of its cell, using the same $z_0$ and the sign already proved. The polynomial
\[
 \sum_{k=0}^n q_k^H(Y-1)^k(Y+1)^{n-k}
\]
has only real nonzero roots. Exactly $j$ are positive if their moduli in the original $X$ variable are below the cut in precisely $j$ cases. This follows from $X=(Y-1)/(Y+1)$ after normalization. Check at least $j$ and $n-j$ sign changes in the coefficient lists for $Y$ and $-Y$, ignoring uncertain signs. Descartes' bounds are exact here because their sum is at most $n$ (inspect the gaps between consecutive nonzero coefficients) and all $n$ zeros are real and nonzero. A strict separator of rank $j$ excludes the collision of roots $j,j+1$.

\section{The neighborhood of the binomial}\label{neighborhood}
The two missing strict signs at the binomial contact prevent the direct use of boxes containing this point. We give the quantitative replacement here.

\subsection{The small neighborhood}
Set $\bar r=n^{-1}\sum r_i$, $u_i=r_i/\bar r-1$, $v=\sum u_i^2$, and
$d_k=\binom nk$, $B_j(k)=\binom kj/d_j$. Denote the elementary symmetric functions of $u$ by $e_j$. Then
\[
 [X^k]f(X/\bar r)=d_k(1+\eta_k),\quad
 \eta_k=\sum_{j=2}^n e_j B_j(k),\qquad e_2=-v/2 .
\]
Indeed, expand each factor as $1+X+u_iX$. For $v\le V_0$ bound $|e_j|\le vD_j$, $D_2=1/2$, and put $B(k)=\sum_{j\ge2}D_j B_j(k)$. In each application $V_0B(n)<1$ is checked. For a prescribed sign $\varepsilon$ and $0<t\le1$ set
$J_j=\varepsilon\sum d_k^p(-t)^k B_j(k)$. We prove
\begin{equation}\label{core}
 \varepsilon(T_pf)(-t/\bar r^p)\ \ge\ J_0+pv C .
\end{equation}

For degrees six and seven the ratio of largest to smallest $r_i$ is at most $1+h_0$ with $h_0=1/15$ in this test. The range of the $u_i$ has length at most $h_0$, so $V_0=nh_0^2/4$ suffices by the variance bound on an interval. Newton's identities and $|\sum u_i^j|\le vh_0^{j-2}$ give
\[
 D_j=\frac1j\left(h_0^{j-2}+V_0\sum_{\ell=2}^{j-2}D_\ell h_0^{j-2-\ell}\right).
\]
Maclaurin's inequalities give $\eta_k\le0$, so the Taylor remainder in $(1+\eta_k)^p$ after the linear term lies between zero and $p(p-1)v^2B(k)^2/(2(1-V_0B(k)))$. We may therefore take
\[
 C=-J_2/2-\sum_{j=3}^n D_j|J_j|
 -\sum_{\varepsilon(-1)^k<0}\frac{d_k^pt^k(p-1)V_0B(k)^2}{2(1-V_0B(k))}.
\]

For $8\le n\le12$ use the following elementary observation. Among vectors $u$ of sum zero and squared norm one, the coefficient vector of $\prod(X+u_i)$ belongs to the convex hull of the two-valued examples. Maximize a linear functional and then the squared norm of the coefficient vector among maximizers. If at least three distinct values occur, factor out one copy of each distinct linear factor as a polynomial $H$. Replacing $H$ by $H\pm\epsilon$ preserves reality and the two leading nontrivial coefficients. This expresses the maximizer as a midpoint of two distinct maximizers, a contradiction. Separation proves the observation. Consequently take $D_j$ equal to $V_0^{(j-2)/2}$ times the largest absolute $e_j$ on the $n-1$ examples
\[
 \underbrace{\sqrt{(n-m)/(mn)},\ldots}_{m},
 \quad\underbrace{-\sqrt{m/(n(n-m))},\ldots}_{n-m},\qquad 1\le m<n ,
\]
rounding up if necessary.

To preserve cancellations, expand $B(k)^a=\sum_\ell H_{a\ell}B_\ell(k)$ with $H_{a\ell}\ge0$. Indeed products of the $B_j$ have this property by conditioning on the union size of independent uniform subsets that must lie in a fixed $k$-set. The coefficients of $\eta_k^a$ in this basis are bounded by $v^aH_{a\ell}$ in magnitude. For $1<p<2$ use $|\binom pa|/p\le(p-1)/(a(a-1))$ for $a\ge2$ and $\sum d_k^p\le\binom{2n}n$. The binomial series in \eqref{core} allows
\begin{align*}
 C={}&-J_2/2-\sum_{j\ge3}D_j|J_j|\\
 &-(p-1)\left(\sum_{\ell}|J_\ell|\sum_{a=2}^{16}\frac{V_0^{a-1}H_{a\ell}}{a(a-1)}
 +\frac{\binom{2n}n V_0^{16} B(n)^{17}}{16\cdot17(1-V_0B(n))}\right).
\end{align*}
Use the same tests for the reciprocal polynomial. The test moduli $t/\bar r^p$ and $\overline{(1/r)}^{\,p}/t$ are ordered since $\bar r\,\overline{(1/r)}\ge1$. The middle test for even $n$ is used only once.

\begin{cert}\label{corecert}
For degrees six and seven under the ratio restriction above and powers in $[\gamma_n,P_n]$, the signs alternate except for the stated binomial equality. For $8\le n\le12$ the same conclusion holds on $[\gamma_n,U_n]$ when both $v(r)$ and $v(1/r)$ are at most $V_0$ in the table.
\[
\begin{array}{c|ccccccc}
 n&6&7&8&9&10&11&12\\ \hline
 P_n&39/32&79/64&5/4&81/64&41/32&333/256&339/256\\
 U_n&P_6&P_7&13/8&13/8&27/16&7/4&7/4\\
 V_0&6/900&7/900&3/8&3/8&1/4&1/10&1/10
\end{array}
\]
\end{cert}
\begin{proof}
Use \code{local.py}, \code{variance.py} and \code{near12.py}. On the initial interval ending at $P_n$ check $C>0$ and $J_0>0$ at the ordinary test points. At the exceptional point $\tau_n$ use $J_0(\gamma_n)=0$ and $\partial_p J_0>0$. On each subsequent interval $[l,u]$ the test is $\inf J_0+uV_0\min(0,\inf C)>0$. The files specify the rational test points or compute and verify them, including their order. For example the first lists for $n=6,7$ are $(.35,\tau_6,1)$ and $(.30,\tau_7,.87)$. All enclosures use rational bounds or fixed-point integers with outward errors. At the binomial equality use Certificate~\ref{lower}.
\end{proof}

\subsection{A larger neighborhood}
Choose $\lambda>0$ so that
\[
 b_i=\frac{\lambda r_i-1}{\lambda r_i+1},\qquad
 \sum b_i=0,\qquad V=\sum b_i^2=y^2.
\]
Here and below $b_i$ denotes a centered factor parameter. The scale exists uniquely by strict monotonicity. For $y<1$, Jensen's inequality gives $\overline{\lambda r}\ge1$ and
$v(r)\le\sum(\lambda r_i-1)^2\le4y^2/(1-y)^2$, also for reciprocal parameters. Thus Certificate~\ref{corecert} covers $y\le3/16$ for $8\le n\le10$ and $y\le2/16$ for $n=11,12$.

\begin{cert}\label{shellcert}
For $8\le n\le12$ and $\gamma_n\le p\le U_n$ one may take $y\le13/16$ in degrees eight through eleven and $y\le11/16$ in degree twelve, with the same conclusions.
\end{cert}
\begin{proof}
For larger $y$ up to these cutoffs, consider $\prod_i(1-b_i+(1+b_i)X)/2^n$. At fixed $y$ its coefficient vector lies in the convex hull of the $n-1$ examples $b_i=y c_i$, with $c$ two-valued as above, since it depends linearly on the elementary symmetric functions. On $y\in[l,u]$ write each factor as a linear interpolation of its endpoints. The Bernstein control vector of index $i$ is the average over choices of $i$ upper endpoints. The weights are common across examples. Split the simplex of mixing vectors $\theta$ by slabs $a\le\sum h_m\theta_m\le b$ with fixed integer tags $h_m$. Its vertices are unit vectors or intersections of two-coordinate edges with the slab boundaries, by perturbation preserving both sums. Check each such mixture of the control vectors at each common index using \eqref{holder} and the same increasing test points and weights on each cell. The files \code{sphere.cpp} and \code{shell12.cpp} verify all signs. The respective numbers of terminal cells are $62,178,569,1642,2352$.
\end{proof}

\section{Pruning by the binary forms}
The remaining calculation is substantially smaller if Lemma~\ref{binary} is applied inside boxes. Here are the precise regions and the verification rule. The symbol $d$ counts distinct input roots. Each entry is conditional on preservation at the tested exponent.

\begin{cert}\label{prune}
For $\gamma_n\le p\le U_n$ a collision is impossible under any of the following bounds. Each column specifies a lower bound on $d$. A dash indicates that no test is used. In degree ten the statistic is $\min\{v(r),v(1/r)\}$. In the other rows the statistic is $16V$. The additional power restrictions are lower bounds.
\[
\begin{array}{cc|rrrr}
n& p\text{ at least}&d\ge4& d\ge5& d\ge6& d\ge7\\\hline
10&\gamma_{10}&1&2&6&-\\
11&\gamma_{11}&15&32&48&-\\
12&\gamma_{12}&17&35&62&128\\
12&43/32&22&38&78&128\\
12&11/8&32&51&87&128\\
12&23/16&46&61&93&128
\end{array}
\]
\end{cert}
\begin{proof}
For column $d_0$ take $m=n+1-d_0$. The forms in degree ten use $i=0$ only. In degree eleven take $i=1,2,2$ in the first three columns. In degree twelve take $i=1,2,2,3$ up to the initial cutoffs $10,21,36,56$ for $16V$. Above them use the combinations supplied by \code{weights12.txt}. Check the signs at zero, infinity and $m-1$ increasing points for $B_c(-z,1)$. The constant and leading coefficients are positive, and the alternating signs imply $m$ distinct negative zeros of $B_c(X,1)$.

Here is how to cover all coefficient vectors for each check. At fixed sum and sum of squares, permit boundary factors and apply the two-value proof of Section~\ref{neighborhood} to the remaining ones. In degree ten normalize the $r_i$ to mean one, allowing zero on the boundary. For $k$ positive entries of which $a$ have the larger value, the two values are
\[
 \frac{10+D\sqrt{(k-a)/a}}{k},\qquad
 \frac{10-D\sqrt{a/(k-a)}}{k},\qquad D^2=k(10+v)-100.
\]
Use $1\le a<k\le10$, $D^2\ge0$ and $a(10+v)\le100$, with equality of the two values allowed. Here $k\ge m$ by Cauchy--Schwarz. For $n=11,12$ let $l,r$ be counts at $+1,-1$ of the centered parameters. Put $k=n-l-r$, $e=r-l$, and $D^2=k(V-l-r)-e^2$. The two remaining values are
\[
 \frac{e+D\sqrt{(k-a)/a}}{k},\qquad
 \frac{e-D\sqrt{a/(k-a)}}{k}.
\]
Enumerate $l+r\le V$, $1\le a<k$, and intersect each range with $D^2\ge0$ and the two values lying in $[-1,1]$. Here $k\ge 2$ by $V\le8$. This includes the all-equal interior case. The fixed boundary factors contribute $X^l$ and constants.

Over an interval in $D$, every factor interpolates linearly. Use the Bernstein control vectors as before. Alternatively, enlarge the two endpoint vectors coordinatewise by the maximal deviation of the controls from their chord at the corresponding Bernstein indices. Their two boxes then contain all controls in their convex hull. Use all controls if needed for nonnegativity.

For a sign test collect the signed expression as $\sum A_k x_k^q$, where $q=p-1\in[l,u]\subset(0,1)$, the $x_k$ are normalized coefficients and the $A_k$ can be rounded down. The positive part is concave in $x$. Bound the adverse part by interpolating its endpoint values in $q$ by convexity. At each endpoint $t$ use a common affine upper bound in $x$ by replacing $x_k^t$ by $(1-t)y_k^t+t y_k^{t-1}x_k$ for some $y_k>0$. Consequently a test on the boxes suffices for all their mixtures. Write $P(t)$ for the positive sum at the lower bounds and $U_t$ for the adverse affine bound at the upper bounds. For $c=(l+u)/2$ one sufficient check is
\[
 2P(c)>\max\{P(u)+U_l,P(l)+U_u\}
\]
by convexity of $P$ and reflection in $c$. Another uses log-convexity:
\[
 P(c)^2>\max\left\{P(u)U_l,\frac{P(l)U_l+P(u)U_u}{2},P(l)U_u\right\}.
\]
These are the quadratic Bernstein coefficients of the product of the two upper chords with opposite parametrizations. The codes \code{certify_prefix.cpp}, \code{inner.cpp} and \code{blend.cpp} implement these tests. The first two verify respectively three and seven rows of single-shift bounds, and the last verifies thirteen adjoining ranges of linear combinations. Lemma~\ref{binary} finishes the argument.
\end{proof}

\section{The outer calculation and the induction}
We give details of the coverage, since signs at selected sample inputs alone would give no bound on $\alpha_n$.

\begin{cert}\label{outer}
For $n=4,5$ start at $p=20153828/2^{24}$, and for $6\le n\le12$ start at $\gamma_n$. Suppose every power from $p$ upwards preserves real-rootedness through degree $n$. No output of degree $n$ at this power has a multiple root outside the equality in Theorem~\ref{main}.
\end{cert}
\begin{proof}
For degrees four through seven use $D=n-3$ groups, by the recurrence bound. Pad with equal neighboring groups as needed. Enumerate compositions of $n$ into $D$ positive parts up to reversal, giving respectively $1,2,6,10$ cases. The distinct groups in nonincreasing order have parameters $r_1=1$, $r_{i+1}/r_i=t_i\in(0,1]$. Use the full closed cube in the interval tests. For separator $j$ choose the group $a$ containing factor $j$ and a test point $z_j/r_a$. Probabilities for groups $i<a$ are $z_j/(z_j+t_i\cdots t_{a-1})$ and for $i\ge a$ are $z_jt_a\cdots t_{i-1}/(1+z_jt_a\cdots t_{i-1})$. Check the order against the next point by using the upper ratio bounds. Test every gap by \eqref{holder} on all endpoints. The initial exponent numerators over $2^{24}$ are $20153828$ through degree six and $20513508$ in degree seven. Split at $3/2$ and stop at $11/4$. For degrees six and seven, boxes with $\prod t_i\ge15/16$ and $p\le P_n$ may use Certificate~\ref{corecert} on the needed portion. The recorded integer checks give $3,70,7695,507450$ terminal sign boxes, respectively, in addition to $114$ and $3559$ local boxes in the last two degrees.

For degrees eight through twelve take each possible collision index $1\le j\le\lfloor n/2\rfloor$, using reversal for the rest. Set the $j$th largest parameter equal to 1. Enumerate $0\le L<j$ larger parameters and $0\le R\le n-j$ smaller ones. The remaining $n-L-R$ equal 1. Store reciprocals on the larger side, so all varying coordinates lie in $[0,1]$. Use the following endpoints in units of $2^{-24}$.
\begin{center}\small
\begin{tabular}{@{}crrrcrr@{}}\toprule
$n$&start&split&$U_n$&end&cases&tests\\\midrule
8&20854969&20971520&27262976&$4$&172&43\,315\,734\\
9&21113407&21233664&27262976&$4$&202&494\,596\,123\\
10&21466521&21495808&28311552&$4$&320&6\,680\,913\,549\\
11&21811318&21823488&29360128&$7/4$&240&22\,353\,676\,657\\
12&22150779&22216704&29360128&$7/4$&352&81\,603\,176\,602\\\bottomrule
\end{tabular}
\end{center}
The end column gives the actual exponent. The start lies below $\gamma_n$, and local results are used only on their stated range. Omit $L=R=0$ up to $U_n$ by Certificate~\ref{shellcert}. For the first three rows add the interval from $U_n$ to $4$ for all cases. Thus with $N=\sum_{j\le n/2} j(n+1-j)$ the counts are $2(N-\lfloor n/2\rfloor)$ plus $N$ in the first three rows. In the last row three large second intervals at $(j,L,R)=(6,5,4),(6,4,5),(6,3,6)$ were each partitioned into 22 adjacent intervals for execution and counted once.

Bisect either the exponent or one occupied parameter interval. In the latter case distribute its occupancy between the children in all possible ways. At equal values including boundary ties there is a path keeping equal factors together. On that path the number of occupied groups, including the fixed central group, never exceeds $d$. Thus branches above Lemma~\ref{inertia}'s bound may be discarded, and the occupied count is a valid lower bound for using Certificate~\ref{prune} on this path. In every other terminal box outside the central estimates, the sign and rank checks of Section~\ref{test} succeed. During the rank homotopy no bound on the number of distinct factors is assumed. Zero interval endpoints are needed only to enclose parameters, since actual inputs have finite positive factors.

To check the central cutoffs without computing $\lambda$, write $t_{ij}=\min(r_i/r_j,r_j/r_i)$. Maximizing the difference over the common scale gives $|b_i-b_j|\le2(1-\sqrt{t_{ij}})/(1+\sqrt{t_{ij}})$, and $nV=\sum_{i<j}(b_i-b_j)^2$. Another bound uses any $z>0$, $g_i=(zr_i-1)/(zr_i+1)$, $S=\sum g_i^2$, $H=\sum g_i^3$. Write $b_i=(g_i+u)/(1+ug_i)$ with $|u|<1$. Convexity in $g$ bounds $(1-u^2)^2/(1+ug)^2$ by its chord $1-2ug+u^2$. Hence
\[
 V=\sum_i(b_i-u)^2-nu^2\le S-2uH-(n-S)u^2\le S+H^2/(n-S).
\]
For the uncentered variance in degree ten, use $s^2\ge2cs-c^2$ with $s=\sum r_i$ and a trial $c$, checking the separable convex upper bound for $n^2\sum r_i^2-(n+v_0)s^2$ at endpoints after rescaling. These tests and the upper bounds outside the table complete the finite checks.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{main}]
In degree two the assertion above $1$ follows from the discriminant. In degree three \eqref{rec} excludes $h\le1$, and the remaining binomial gives $(1+X)(1+(3^p-1)X+X^2)$ after scaling. Lemma~\ref{last} applied above $1$ therefore gives preservation and simplicity. In degrees four and five apply Lemma~\ref{last} at the common starting value in Certificate~\ref{outer}. A failure above it contradicts that certificate at the last failure. Closedness gives preservation at the start, and the same certificate gives simplicity throughout. Now proceed in order from six to twelve. All lower degrees are strict at and above the current starting value. A failure strictly above it again contradicts Lemma~\ref{last} and Certificate~\ref{outer}. Taking limits from above gives the endpoint. Reapplying Certificate~\ref{outer} at every power on the ray gives the equality characterization. Certificate~\ref{lower} and the smaller counterexamples give necessity.
\end{proof}

\section{Reproducing the calculation}
\paragraph{Access to the verification files.}
The full source archive, including the C++17 programs, data, Python drivers and reproduction guide, is available via the source download at \url{https://aixiv.online/abs/2612.13227}. This deposit includes the independent Arb check of the binomial contacts.

The ancillary directory contains source, data, terminal counts and a reproduction guide. Assertions must be enabled. The outer grid uses a scale $F=2^{50}$ with unsigned 64- and 128-bit arithmetic. Candidate points, weights and subdivision decisions may use floating point. Square-root proposals are bracketed by integer squaring. Dyadic powers use repeated square roots and multiplication, rounded outwards. In the probability recursion each step is a convex combination of two entries, so truncation accumulates at most $n/F$ per coordinate. Perturbing the probabilities adds at most the sum of their absolute errors. In a mean section the true sum in grid units lies in $[T,T+n]$. With endpoint sum $s$ and $k>0$ equal free entries, using $\lfloor\max(T-s,0)/k\rfloor$ adds at most $n+k$ units in total. The rational tilt and factor conversions use bounds $2^{38}$ and $2^{36}$ on the tilt components and factor denominators, respectively, for the large grid. The shortcuts cap quadratic coefficients at $8192$, giving individual terms below $2^{114}$ at scale $F^2$, and sums below $2^{128}$. The small-degree tree is passed from a proposal program to a separate integer verifier.

The shell, binary-form and phase programs assume IEEE binary64 round-to-nearest, with contraction and fast math disabled. Basic interval operations are enlarged outward, and comparisons of powers use dyadic exponents and square roots. File names and the individual compiler switches are in the reproduction guide. Checking the task list or reading a log alone does not re-evaluate the inequalities. The proof relies on the programs and the stated arithmetic model. It has not been formalized in a proof assistant.

\appendix
\section{A phase certificate through degree thirteen}\label{angle}
We supply the upper bound used for degrees eleven and twelve. It suffices to prove strict preservation on $[7/4,11/4]$. Indeed the linear map taking the ordinary coefficient product with a fixed $f\in\HH_d$ is invertible and takes $\HH_d$ into itself by Mal\'o's theorem \cite[Theorem 33.8(3)]{K}. An open set of simple-rooted positive polynomials has open image. Every image point is simple-rooted because arbitrarily small perturbations can split a multiple real root into a nonreal pair. Apply this observation repeatedly to increase the exponent by integers.

\subsection{From a sign to a root count}

For $f(X)=\prod_{i=1}^d(1+\lambda_i X)$ with positive parameters, use the strictly increasing phase $\sum\arctan(\lambda_i t)$ to choose $t_j>0$ at phase $j\pi/2$ for $1\le j<d$. Positive constant factors can always be removed. Put $Q(X)=f(t_j X)/f(t_j)=\sum q_k X^k$. Then
\[
Q(X)=\prod_{\nu=1}^{n}(1-b_\nu+b_\nu X),\quad
0\le b_\nu\le1,\qquad Q(\mathrm i)=\mathrm i^j/m,
\]
with $n=13$ after padding by constants, and $1\le m\le2^{n/2}$. Always use the \textbf{sum of individual arguments} $j\pi/2$, retaining the winding number. The angles are $\phi_\nu=\arg(1-b_\nu+\mathrm i b_\nu)\in[0,\pi/2]$.

We prove for all such $Q$ and $7/4\le p\le11/4$ the inequality
\[
\Delta_p(q)=\sum_{k=0}^n(-1)^{k+j}q_k^p>0. \tag{A1}
\]

It suffices to consider $1\le j\le\lfloor n/2\rfloor$ because of coefficient reversal, which changes the phase index to $n-j$ without changing the signed quantity. Together with the signs at 0 and infinity this gives $d$ distinct negative roots by evaluation at $-t_j^p$. 

\subsection{Extreme coefficient vectors}

For a fixed complex value and phase index, all $q$ belong to the convex hull of examples with at most two distinct probabilities strictly between zero and one. To prove it maximize an arbitrary linear functional on this compact set, choosing a maximizer of greatest squared Euclidean norm of the coefficient vector. If three distinct interior factors occur, write their product as $H$ and replace $H$ by
\[
H(X)\pm\epsilon(X-1)(X^2+1).
\]

The three simple negative roots persist for small positive $\epsilon$, and the value at 1 is unchanged. Thus the replacements have the required normalized product form. The value at $\mathrm i$ is unchanged. By continuity along the perturbation the sum of the angles is also unchanged, since it is fixed modulo $2\pi$. This writes the maximizing vector as the midpoint of distinct maximizers, contradicting the norm choice. Convex separation proves the claim.

Besides the deterministic output at $j$, the list is parameterized by the number $l$ of factors $X$, the number $M$ of active factors, and the multiplicity a of the larger interior angle. The other factors are 1. Put $w=j-l$ and $b=M-a$. Then $0\le l<j$, $w<M\le n-l$, $1\le a<M$. One common angle is obtained by equality in the following parametrization.
\[
\phi_1=\rho+\sigma u/a,\quad\phi_2=\rho-\sigma u/b,\quad 0\le u\le1,\quad
\rho=\pi w/(2M),\;
\sigma=\frac{\pi}{2M}\min(a(M-w),bw).
\]

The unnormalized polynomial is
\[
A(u,X)=X^l(\cos\phi_1+X\sin\phi_1)^a(\cos\phi_2+X\sin\phi_2)^b.
\]

Here $m=A(u,1)$ is nonincreasing in $u$ since $\log(\cos\phi+\sin\phi)$ is concave. The coefficient vector sought is that of $A/m$.

\subsection{Covering the arcs}

The program bisects the interval of $u$ until its length $h$ satisfies $\sigma h\le$ the chosen step. It encloses $m$ by evaluating the endpoints. For every $m$ bin retain all the arcs whose enclosures meet it. The bins have shared endpoints and cover $[1,256]$.

On each retained arc approximate A by cubic Hermite interpolation using the values and $u$ derivatives at both endpoints. Its four Bernstein vectors are $A_0,A_0+hA'_0/3,A_1-hA'_1/3,A_1$. In coefficient 1-norm the uniform error is bounded by
\[
m_{\rm hi}(2\sigma h)^4/384 .
\]

Indeed, each factor and its derivatives in its angle have coefficient 1-norm $\cos\phi+\sin\phi$. The multinomial expansion of the fourth $u$ derivative bounds its 1-norm by $m(2\sigma)^4$. Apply the scalar Hermite remainder to each linear functional of dual norm one. This yields the vector bound without an extra dimension factor.

Each of the four vectors has strictly positive sum, checked with outward intervals. Normalize each by its own sum, and snap it to a nonnegative probability vector in units of $2^{-44}$ with sum exactly one. The replacement errors in coefficient 1-norm are enclosed by interval arithmetic, including any clipping. Denote the four errors by $e_i$. For each $u$ use convex weights proportional to the ordinary cubic Bernstein weights times the four positive sums. Let $W$ be the weighted combination of the four snapped vectors and $e$ the corresponding weighted average of the $e_i$. Write $J$ for the unnormalized Hermite polynomial and $d_0=m_{\rm hi}(2\sigma h)^4/(384m_{\rm lo})$. Then
\[
m\,\|A/m-W\|_1\le 2\|A-J\|_1+J(1)\|J/J(1)-W\|_1
\le 2 m d_0+ m(1+d_0)e .
\]

Indeed $\|W\|_1=1$ and $|J(1)-m|\le\|A-J\|_1$. This works even for Bernstein vectors having slightly negative coordinates. For the steps used $d_0<0.01$ by $m_{\rm hi}/m_{\rm lo}\le e^{2\sigma h}$, or directly by the logged bounds. Thus the Lipschitz constant $p$ of (A1) on the probability simplex, at most 3, gives an error less than or equal to $4(e+2d_0)$. The stored per-row charge is $E_i=e_i+2d_0$ rounded up. These inequalities pass to arbitrary mixtures of the true rows by linearity of mixing and the norm triangle inequality.

\subsection{A pairwise test on the whole convex hull}

Use $h_p(x,z)=(x^p-z^p)/(x-z)$ with the continuous value at equality. For a probability mixture with weights $a_i$, let $q=\sum a_i x_i$ where $x_i$ are the snapped rows. On one coordinate, abbreviating its values by $u_i$ and $s=\sum a_i u_i$, the exact Jensen gap is
\[
\sum a_i u_i^p-s^p
=\frac12\sum_{i,h}a_i a_h
 (u_i-u_h)\big[h_p(u_i,s)-h_p(u_h,s)\big].
\]

Indeed symmetrization gives $\sum a_i(u_i-s)h_p(u_i,s)$. The expression multiplying the two weights is $(u_i-u_h)^2$ times the second divided difference of $x^p$ at $u_i,u_h,s$. As a function of $s$ it is nonincreasing for $1<p\le2$ and nondecreasing for $p\ge2$. This follows from the simplex integral of the second derivative, or by integrating along segments twice, first translating by a small positive constant to avoid singularities at zero, then taking limits. If $u_i=u_h$ the expression is identically zero.

Write $\epsilon_k=(-1)^{k+j}$. For each coordinate choose a lower bound $z_k$ for its values in the bin if $\epsilon_k=1$ and $p\le2$, or $\epsilon_k=-1$ and $p\ge2$. Use an upper bound otherwise. The bounds used can extend by $2^{-12}$ beyond the range, staying nonnegative. At 2 either orientation is valid. Consequently a sufficient condition for (A1) on the entire bin, including the row approximation error, is strict positivity for every pair $x$,$y$ of the snapped rows, including equal rows, of
\[
\begin{aligned}
D_p(x,y)={}&\Delta_p(x)+\Delta_p(y)-4(E_x+E_y)\\
&-\sum_k\epsilon_k(x_k-y_k)
  [h_p(x_k,z_k)-h_p(y_k,z_k)] .
\end{aligned}
\tag{A2}
\]

In fact $\Delta_p(q)-4\sum a_i E_i$ is bounded below by the average of (A2) with weights $a_i a_h/2$. The $z$ choices allow the contributions of each individual row to be precomputed.

\subsection{Covering all real exponents}

On each interval of length at most $1/4$ on one side of 2 the program uses degree-eight interpolation of (A2) in $p$ at nine equally spaced dyadics including both ends. The matrix \code{inv} divided by 88200 converts these values to Bernstein coefficients. It is checked by integer multiplication at startup. The interpolation error is less than $2.7\cdot10^{-7}$ throughout, by the following estimate.

For $0<x\le1$, put $L=-\log x$. Then
\[
x^p L^9/9!\le x(4/3)^9,\qquad
\big|\partial_x(x^p\log^9 x)\big|/9!\le (3+3/4)(4/3)^9.
\]

Use $L^i/i!\le (4/3)^i e^{3L/4}$. The derivative bound holds also up to $1+2^{-12}$ by $\log x\le2^{-12}$ there. By the mean value theorem it bounds the derivative of order nine in $p$ of $h_p$, divided by $9!$. The two probability sums in (A2) cost at most $2(4/3)^9$ in these units, the differences of the $h$ terms at most $2\cdot2\cdot(3+3/4)(4/3)^9$, since $\|x-y\|_1\le2$. The product of distances to the nodes is at most $8!/32^9$. In grid units, for a point between nodes $i$ and $i+1$, the product is at most $(i+1)!(8-i)!\le8!$. Thus the bound is $17(4/3)^9 8!/32^9$ as claimed.

\subsection{Arithmetic, reproduction and results}

\code{anglecert.cpp} uses IEEE binary64 round to nearest, no fast math or multiply-add contraction. The interface to the outward square-root and power primitives is in \code{body1.hpp}. The remaining interval operations enlarge each endpoint result in both directions by a relative allowance $2^{-50}$ and an absolute $2^{-970}$ term. This more than covers rounding in the endpoint and the guard calculation itself. Only finite values in the asserted range are used. Sine and cosine at angles in $[0,\pi/2]$ use Taylor polynomials through degrees 29 and 28 with an absolute allowance $2^{-70}$, justified by the factorial remainders at $1.58$. The hexadecimal bounds on $\pi/2$ are independently verified by the alternating arctangent series in Machin'$s$ identity. All interpolation nodes, shifts $2^{-12}$ and snapped coordinates are exact dyadics. In the divided difference formula the positive denominator is exact, or the case $z=0$ uses $x^{p-1}$ directly.

The terms $\Delta_p(x)-4E_x$ are stored as lower endpoints of enclosing Bernstein intervals. For each $h$ term the program checks an absolute enclosure error below $2\cdot10^{-7}$ in every Bernstein coefficient. Multiplying the differences by $x_k-y_k$ and summing costs less than or equal to $8\cdot10^{-7}$ by the 1-norm bound. The final pair loop uses ordinary binary64 on these precomputed entries. Each entry is below 10 in absolute value. With at most 17 coordinates the running sum is less than 400 in absolute value, and fewer than 100 rounded operations with accumulated absolute error below $10^{-10}$ suffice (subtraction errors for $h$ terms are multiplied by numbers of magnitude at most one). Hence a computed lower margin above $1.2\cdot10^{-6}$ pays for arithmetic and interpolation. All nine Bernstein coefficients must pass, establishing strict positivity throughout the interval by the convex combination property of the Bernstein basis.

For degree 13 the recorded 24 cases comprise 293,520 arc segments, 5,455 nonempty bins, 2,354,432 row occurrences and 662,093,552 pair tests. The smallest recorded pre-allowance margin was approximately $1.5080\cdot10^{-5}$. This count includes repeated tests of vertices on adjacent bins or exponent intervals.

\section*{AI Declaration}
Mingon Kim chose the research question and directed the investigation. OpenAI Codex developed the proofs, wrote and ran the computational checks, searched for related work and drafted the manuscript. The computations are computer-assisted proofs subject to the stated assumptions. They have not been checked in a proof assistant. The mathematical assertions and references are the author's responsibility.

\end{document}